\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Finite patterns for invasion cycles on oriented trees}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\supp}{\operatorname{supp}}

\allowdisplaybreaks[2]
\begin{document}
\title[Finite patterns for invasion cycles]{Finite patterns for invasion cycles on oriented trees}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Fix who eats whom on a tree and allow the rate coefficients to vary.
We prove that finitely many patterns characterize the possibility of a
strict invasion cycle in a self-limited Lotka--Volterra system.
Intrinsic growth is unrestricted. Each pattern edge can be replaced by any odd path with the correct
product of signs. The same finiteness holds separately for a weaker
test allowing neutral departures. For strict cycles there are universal
bounds on the necessary number of steps and on the number of species
that change membership. Strict witnesses can have unit interaction
magnitudes, uniform positive margins and rational coefficients of
logarithmic bit length, allowing self-limitation as small as order $1/n$.
The proof gives neither numerical bounds nor a stopping rule for
enumerating all patterns.
Independently, an effective test for any given tree uses
$2^{O(n^2)}$ arithmetic operations. The exponent has the right order
for listing all possible labelled invasion graphs, even for trees of maximum
degree three with prey-dependent consumers.
\end{abstract}
\maketitle

\section{A finite obstruction problem}

A community can be resistant to small perturbations of its resident
populations and still be replaced after a new species arrives.
Invasion graphs organize these possible replacements
\cite{HS,SS}. Cycles are a particular obstacle to using the graph
to order communities \cite{B}. Senge \cite{S} asked which feeding maps
can have such cycles, including maps with a tree as their underlying
undirected graph. Here we retain the directions of all feeding links.
The feeding directions stay fixed while the magnitudes vary.
We extend the path substitution of \cite{P} to trees and use its
sign and parity conditions as labels in a classical tree theorem.

Let $G$ be a finite simple tree. Write $i\to j$ if $i$ eats $j$.
Edges have one direction. We study the system
\[
 \dot x_i=x_i r_i(x),\qquad
 r_i(x)=b_i-d_i x_i+\sum_{j\sim i} A_{ij} x_j,\qquad d_i>0.
\]
The sign $s_{ij}$ of $A_{ij}$ is $+1$ for $i\to j$ and $-1$ for
$j\to i$. Intrinsic growth $b_i$ is unrestricted unless stated
otherwise. A community is a nonnegative equilibrium, including the empty one, with support
the species of positive abundance. A strict arrow from a community
$x$ to a different community $y$ requires
\[
 r_i(x)>0\quad (i\in\supp y\setminus\supp x),\qquad
 r_i(y)<0\quad (i\in\supp x\setminus\supp y).
\]
The \emph{departure} graph keeps only the second test and replaces
$<$ by $\le$. Call an oriented tree positive for a rule if some
\emph{single} choice of coefficients gives a directed cycle under that
rule. No periodic trajectory is required.

For a path $P=(i_0,\ldots,i_l)$ read its sign from the indicated end,
\[
 \sigma(P)=\prod_{a=1}^l s_{i_{a-1},i_a}.
\]
Say $H\preceq G$ if $G$ contains a subdivision of $H$ in which the
path representing each edge $ij$ of $H$ has odd length and sign
$s^H_{ij}$ when read from $i$ to $j$. Branch vertices and internal
vertices are disjoint, and different paths intersect only at common
ends. Oddness makes the requirement independent of the end chosen.
Concatenation gives transitivity.

\begin{theorem}\label{main}
For each of the strict and departure rules there is a finite family
$\mathcal B$ of oriented trees such that $G$ is positive exactly when
$H\preceq G$ for some $H\in\mathcal B$. For either rule there is an
absolute bound on the length of a cycle needed to witness positivity,
and on the number of species whose membership varies on it.
\end{theorem}

\begin{theorem}\label{uniform}
There are constants $c>0$ and $C<\infty$ with the following property.
Every strict-positive tree on $n$ vertices has a strict cycle as in
Theorem~\ref{main} with $A_{ij}=s_{ij}$ and rational $b_i,d_i$ of
absolute numerator and denominator at most $Cn$. It satisfies
\[
 c/n\le d_i\le C,\qquad |b_i|\le C.
\]
Every positive abundance on the cycle is in $[c,C]$ and every required
strict invasion or departure inequality has margin at least $c$.
\end{theorem}

The bounds concern the existence of a possibly different realization.
They put no upper bound on cycle lengths at prescribed coefficients.
The proofs do not supply numerical universal constants or a stopping
rule for compiling the complete list. Section~\ref{alg} gives an
independent decision procedure that needs neither. We do not assert
that the two lists coincide.

\section{Making a feeding link longer}

Positive multipliers on rows of $r$ preserve every test. So do
positive changes of abundance units. We may arrange $A_{ij}=s_{ij}$
by choosing a row factor and a column factor at one root, then
propagating. For an edge from a parent to a child in the rooted tree,
the parent's row factor determines the child's column factor, and the
parent's column factor determines the child's row factor. This gives
two unit magnitudes on that edge and leaves positive diagonal costs.
Write $K$ for the skew matrix of signs. Every principal block of $D-K$
with $D=\operatorname{diag}(d_i)$ is invertible, by its positive
quadratic form. Each support identifies at most one community.

\begin{lemma}\label{insert}
If $H\preceq G$, every cycle on $H$ lifts to one of the same length
on $G$, with the same changes of membership on the old vertices and
no changes of membership elsewhere. This holds for either rule.
\end{lemma}
\begin{proof}
It suffices to insert two vertices on one edge. Repeatedly shortening
any three successive links to a single edge with their product sign
reduces the general case to these insertions in reverse order.
Start with skew interactions and an entry $k$ in row $i$, column $j$.
Replace the edge by $i,u,v,j$ with successive skew entries $a,b,c$
in this reading order. Take $a,b$ of the prescribed unit signs and
$c=k(1+\delta^2)/(ab)$, where $\delta>0$. The sign condition gives
the prescribed sign of $c$.

With both new damping coefficients $\delta$ and intercepts
$L(\delta-b), L(\delta+b)$, the two balances give
\[
 \binom{x_u}{x_v}=L\binom{1}{1}+
 \frac1{1+\delta^2}\begin{pmatrix}\delta&b\\-b&\delta\end{pmatrix}
 \binom{-a x_i}{c x_j}.
\]
Substitution in the endpoint rows gives the old skew pair $k,-k$,
constant additions $aL,-cL$, and additional damping
$\delta a^2/(1+\delta^2),\delta c^2/(1+\delta^2)$.
Subtract the additions from the old intercepts and damping beforehand.
For small $\delta$ damping stays positive. Choose $L$ large enough
to give two positive coordinates on every row of the cycle.
The old rates are preserved even for absent species, including exact
ties. Vertices outside the subdivision stay absent. Because $G$ is a
tree there are no further edges between the vertices used.
\end{proof}

\section{Why only finitely many patterns are needed}

\begin{lemma}\label{wqo}
Every infinite sequence of oriented trees has a pair $i<j$ with
$G_i\preceq G_j$.
\end{lemma}
\begin{proof}
Root each tree arbitrarily. At vertex $v$ record two bits, depth
modulo two and the sign of the path from the root to $v$, taking the
empty product to be one. Apply the labelled tree theorem of Kruskal
\cite{K} with these four colours ordered by equality. It gives an
earlier tree embedded homeomorphically into a later one, preserving
colours and descent. Along an embedded parent--child link the parity
bit changes, giving odd length. The quotient of the two path signs
is the product along the link, giving the required edge sign.
\end{proof}

For clarity, the version of the tree theorem used here follows by
the minimal bad sequence argument of Nash-Williams \cite{NW}. If the assertion for four-coloured
rooted trees failed, choose a sequence without a comparable pair,
minimizing the number of vertices at each position subject to bad
continuation. Allow a root to map to any vertex, with its children
mapped into distinct child branches. The collection of immediate
child trees in the sequence is well-quasi-ordered. Otherwise take
a bad sequence of them and pass to a subsequence with strictly
increasing parent indices, possible since finitely many parents
provide only finitely many trees. Splice this sequence at its first
parent index. No earlier retained tree embeds into a spliced tree
since it would embed into the latter's parent. This contradicts
minimality there.

Finite lists from a well-quasi-order are themselves well-quasi-ordered
by subsequence embedding (Higman's lemma \cite{Hig}). Indeed in a minimal bad sequence of lists
none is empty. Pass to an infinite subsequence whose last letters
are nondecreasing, using infinite Ramsey on pairs coloured by whether
the earlier letter is below the later. Replace the sequence starting
at the first such index by those selected lists with the last letters
deleted. A comparison between two shortened lists extends by their
last letters, and a comparison from the retained prefix extends as
well. This contradicts minimality. Now list the children of each
tree in arbitrary order, retaining an infinite subsequence with one
root colour. Comparable child lists give a tree embedding at the
roots, the final contradiction.

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{insert} positivity is upward closed. Take the minimal
positive trees up to isomorphism. A proper reduction decreases the
number of vertices, so every positive tree contains a minimal one
in the stated order. Infinitely many distinct minimal members would
contradict Lemma~\ref{wqo}. Choose one cycle per minimal member.
Taking maxima over this finite collection and applying
Lemma~\ref{insert} proves the bounds.
\end{proof}

For a forest a cycle projects to a nonconstant closed walk on at least
one component after repetitions are suppressed. Conversely use a cycle
on one component and leave every other species absent. Hence testing
the components suffices.

\section{Uniform strict witnesses}

We prove Theorem~\ref{uniform} by lifting all paths at once. The
point is to keep the effect of a long path from decaying to zero
without making any required abundance or invasion margin small.

\begin{proof}[Proof of Theorem~\ref{uniform}]
For each minimal strict pattern normalize to unit skew entries.
With supports fixed, all positive coordinates and all tested margins
are continuous functions of the coefficients near the witness, by
invertibility. Choose rational intercepts and damping in that
neighbourhood. Since the list is finite there is a common tolerance
$\eta>0$ for entrywise perturbations of the effective rate matrices
of these witnesses, preserving their cycles, with all positive
abundances bounded above by some $M$ and below by some $\rho>0$,
and all required margins at least $\rho$.

Take an embedding into an $n$-vertex tree. Use unit signs on the whole
tree. On each substituted path with $m>0$ new vertices, $m$ is even.
Give the new vertices damping $\delta=\gamma/n$ for a fixed small
positive rational $\gamma$. On the internal path let
$B=\delta I-K_{\rm int}$. The determinant of a consecutive block of
length $l$ is $Z_l$, where
\[
 Z_0=1,\quad Z_1=\delta,\quad Z_l=\delta Z_{l-1}+Z_{l-2}.
\]
This counts matchings weighted by $\delta$ for each uncovered vertex.
Fixing the uncovered set leaves at most one perfect matching on its
complement. Thus $Z_m\ge1$, $Z_m-1\le e^\gamma-1$ and
$Z_{m-1}\le e^\gamma-1$, by the binomial bound.
The end diagonal entries of $B^{-1}$ are $Z_{m-1}/Z_m$.
Its first-to-last entry is the product of the forward signs divided
by $Z_m$, by the cofactor expansion along the path. The reverse
entry has the opposite sign. All entries in the first and last
columns are bounded in absolute value by $e^\gamma$, since their
numerators are signed determinants of remaining end segments.

Let $E$ denote the old vertices, $J$ all internal vertices and $\mathcal D$
the direct sum of the internal blocks. Put
$b_J=\mathcal D L\mathbf1$ for an integer $L>2Me^\gamma+1$.
Subtract $K_{EJ} L\mathbf1$ from the original intercepts on $E$.
The internal solution and its effect on the linear part of the old
rates are
\[
 x_J=L\mathbf1+\mathcal D^{-1}K_{JE}x_E,\qquad
 K_{EJ}\mathcal D^{-1}K_{JE}.
\]
An unsubdivided edge stays in $K_{EE}$ with $Z_0=1$ and
zero additional damping. For each subdivided edge the effective
coefficient is its original
sign divided by $Z_m$. The added diagonal cost at either endpoint is
$Z_{m-1}/Z_m$. The maximum degree among the patterns is a constant,
so choosing $\gamma$ sufficiently small puts the entire effective
matrix within $\eta$. This choice is independent of $L$ and $n$.
Solve each old support in the effective matrix. The displayed
internal solution then has every coordinate between 1 and $2L$,
since each block has only two endpoint inputs. Unused vertices are
absent and may have unit damping and intercept $-1$.

Only the old vertices change membership. The old damping and shifted
intercepts range over fixed finite sets. The new damping and
intercepts are $\gamma/n$ and $L(\gamma/n+k)$ with
$k\in\{-2,-1,0,1,2\}$. Choosing common bounds over the finite
witness list proves all conclusions.
\end{proof}

One consequence concerns how difficult a positive certificate can
be to write down. A host may have many vertices occupied throughout.
Nevertheless the number of support masks is bounded, each coefficient
needs $O(\log(n+1))$ bits, and each balance can be checked by rational
elimination in polynomial bit complexity. In particular the strict
existence problem has polynomial size certificates even when a
direct search would examine exponentially many supports.

\section{An effective decision and the number of possible graphs}\label{alg}

The finite basis theorem does not by itself furnish a list to search.
We give a separate test requiring only the given orientation.
Call a graph labelled when each of its vertices retains the
corresponding support subset of the given species set.

\begin{theorem}\label{decide}
For a given oriented $n$-vertex tree all realizable labelled strict
invasion graphs and departure graphs can be listed in $2^{O(n^2)}$
arithmetic operations over the integers, including sign tests.
In particular this decides positivity. The same upper bound holds
when a specified subset of consumers must have $b_i\le0$.
\end{theorem}
\begin{proof}
Normalize to unit signs as before, which preserves any such growth
restriction. Use $2n$ variables $b_i,d_i$. For each connected set $U$
and $i\in U$ form
\[
 f_{i,U}=\sum_{j\in U} b_j\,\sigma(P_{ij})\,Z(U\setminus P_{ij}),
 \qquad Z(W)=\sum_{M}\prod_{v\in W\setminus V(M)}d_v ,
\]
where $M$ runs over matchings of the induced forest on $W$,
$P_{ij}$ is the path from $i$ to $j$, and the length-zero sign
is one. Indeed $\det(D-K)_{WW}=Z(W)$, since only fixed points
and transpositions contribute to the permutation expansion.
The $ij$ entry of the adjugate on $U$ is
$\sigma(P_{ij}) Z(U\setminus P_{ij})$. To see this, expand the
cofactor by completing the open path from $i$ to $j$ with a formal
entry at $(j,i)$. In the determinant its cycle contributes sign
$(-1)^{|P_{ij}|-1}$, cancelling the minus signs along the path.
The remaining vertices contribute their principal determinant.

Compute the realizable sign lists of these polynomials together with
$d_i$ and $b_i$, retaining those with $d_i>0$ and the desired growth
signs. For each list, include a support $S$ if for every $i\in S$
the sign of $f_{i,U}$ is positive in its component $U$ of $S$.
This is Cramer's rule with a positive denominator. The empty support
is included. For a missing $j$ use the sign of $f_{j,U}$ in its
component of $S\cup\{j\}$. It gives the missing rate sign at $S$,
since the augmented solution at $j$ times the positive Schur
complement is that rate. Positivity follows by taking the ratio
of principal determinants. We now have every sign needed for either
graph. Thus testing each graph for a cycle gives both necessity and
sufficiency, including at zero rates.

There are $s\le n2^{n-1}+2n$ polynomials of degree at most $n$.
Listing their coefficients by matchings takes $2^{O(n)}$ operations.
Apply the realizable sign determination algorithm in
\cite[Theorem 2.15]{Basu} on the full space of dimension $2n$
(take the defining polynomial zero). Its complexity including
signs is bounded by $s^{2n+1}n^{O(n)}$ operations. Signs obtained
over a real closed infinitesimal extension are realizable over
the reals by transfer, since existence for each sign list is a
first-order statement with integer coefficients. Checking all pairs
of supports per list costs $2^{O(n)}$ further operations per list.
Removing duplicates stays within the bound.
\end{proof}

The cost above is for arithmetic operations, with no bound asserted
here on the bit cost of the sign determination subroutine.
The following lower bound concerns explicit enumeration, not the
decision problem. It already holds in feeding hierarchies.

\begin{theorem}\label{lower}
For all $n\ge 8$ there is an oriented tree of maximum degree
three and diameter $O(\log n)$ with $2^{\Omega(n^2)}$ distinct labelled
strict invasion graphs as coefficients vary. All consumers can have
strictly negative intrinsic growth and all basal species strictly
positive growth. The same lower bound holds for labelled departure graphs.
\end{theorem}
\begin{proof}
Take a balanced full binary tree with $2m$ bottom vertices, where
$2m$ is a power of two. Let every parent eat its children. At each
bottom vertex attach two prey leaves, one permanent and one optional.
Add a predator $h$ eating the root $r$ only. This gives $n=8m$.
Call the original binary tree and the permanent leaves the core.
Statements about permanence refer only to the supports we use below.

Use unit damping everywhere and unit skew magnitudes in the core.
Give the root abundance one and multiply by three at each successive
depth. Write this vector as $x^0$ and set core intercepts to
$(I-K)x^0$, using only core edges. At every consumer these are
negative, since even one child supplies three times its abundance,
and the cost from its parent is at most a third of its abundance.
The permanent leaves have positive intercepts.

Give all optional edges and the edge to $h$ a common small magnitude
$\varepsilon>0$. For each optional leaf $j$ attached at $p_j$ put
\[
 \alpha_j=[(I-K)^{-1}]_{r,p_j}>0,\qquad b_j=w_j/\alpha_j
\]
with $w_j>0$ to be specified. The path cofactor formula gives the
strict sign of $\alpha_j$. Every support consisting of the core and
an arbitrary set $S$ of optional leaves is feasible for small
$\varepsilon$, by continuity at zero. Its root abundance is
\[
 x_r(S)=1+\varepsilon\sum_{j\in S} w_j+O(\varepsilon^2).
\]
Indeed every included optional leaf has abundance $b_j+O(\varepsilon)$,
and its only input to the core is $\varepsilon$ times that abundance.
For the finitely many supports involved the error bound is uniform
once $m$ and the weights are fixed.

Set $b_h=-\varepsilon-\varepsilon^2(2^m-\tfrac12)$.
The sign of its rate is the sign of
$\sum_{j\in S}w_j-(2^m-\tfrac12)$ for small $\varepsilon$ and
integer weights. If positive, the augmented support including $h$
is feasible by the Schur complement and continuity of all the old
coordinates. If negative, it is infeasible. Thus both graphs record
this sign even through the list of feasible supports alone.

Give $m$ optional leaves weights $1,2,4,\ldots,2^{m-1}$.
Independently give each of the other $m$ leaves an integer weight
from 1 through $2^m$. Testing that leaf together with subsets of
the first group locates the first integer subtotal at which the
rate is positive, namely $2^m-w_j$. This recovers all $m$ choices.
There are at least $2^{m^2}$ different graphs.

For arbitrary $n\ge8$ take the largest power of two $m$ with
$8m\le n$, so $m>n/16$. Attach any remaining vertices above $h$
as a balanced binary tree of consumers eating their respective
parents, with negative intrinsic growth. Use one child at $h$ to
start the added tree. All original support tests still distinguish
the graphs when the new vertices are absent. This preserves the
degree and diameter bounds.
\end{proof}

\section{Adding species under feeding constraints}

Consider now the convention that $b_i<0$ for every consumer
and $b_i>0$ for every basal vertex. The general odd replacement
above can violate this constraint. The following two extensions
respect it. An example with these signs uses the path with
links $0\to1,\ 2\to1,\ 3\to2,\ 3\to4,\ 5\to4$. Set $A=K$,
$d_i=1/10$ and $10b=(-2,2,-1,-2,2,-1)$. Solving on each
support gives the strict cycle
\[
 \{1,2,3,4\}\to\{0,1,3,4\}\to\{0,1,4,5\}\to\{1,2,4,5\}
 \to\{1,2,3,4\}.
\]

\begin{proposition}\label{obligate}
Under this sign convention, positivity for either rule passes from
a connected subtree with inherited directions to the entire tree,
using the basal set of each tree separately. It also survives
replacing any link $i\to j$ by an odd path of length at least three with the same product
of signs on which both endpoints eat their adjacent interior vertex.
An example is $i\to u\leftarrow v\leftarrow j$. Both operations
preserve length, membership changes on the old vertices and rate
ties, with no new changes of membership.
\end{proposition}
\begin{proof}
Add one leaf at a time, possibly at a previously added vertex.
A new predator stays absent with intercept so negative that it
cannot invade any row. If an old vertex $i$ eats a new leaf, use
unit skew entries there and give the leaf damping $M$ and
intercept $ML$. Its abundance is $L-x_i/M$. Subtract $L$ from
the old intercept and $1/M$ from the old damping at $i$. Large
$M,L$ give positive damping, positive leaf abundance everywhere
and a negative intercept at $i$. Substitution preserves even
untested old rates.

Normalize to unit skew magnitudes. For the subdivision take the
even internal path and $B=\delta I-K_{\rm int}$ as in the proof
of Theorem~\ref{uniform}. Use unit skew magnitudes except on
the last link, where we use $Z_m=\det B$. Substitution restores
the old edge exactly by the inverse entry formula. The added
endpoint dampings $Z_{m-1}/Z_m$ and $Z_m Z_{m-1}$ tend to zero
as $\delta$ decreases to zero. Fix small enough $\delta$ and
deduct them from the original dampings.

The internal species have no prey outside their path. Choose
$y>0$ internally so that $By$ is negative on consumers and
positive on basal vertices. For example give each vertex
$y_v=R^{h_v}$, where the integers $h_v$ strictly increase
from consumer to prey, and take $R$ large. Every consumer has
a prey term dominating its damping and all predator terms.
Give the internal path intercepts $LBy$. Its solution equals
$Ly$ plus a fixed linear function of the two endpoint abundances.
For large $L$ it stays positive throughout the cycle. Both
endpoint intercepts are reduced by positive multiples of $L$
to cancel the constant inputs, making them negative as required.
All old rates on the cycle are preserved.
\end{proof}

There is a further way of using an unrestricted example when
incorporating it into a larger feeding map. A positive-growth
vertex may need support from outside the example. Its path to food
need not be private.

\begin{theorem}\label{ambient}
Let a tree on a set $S$ carry a strict cycle with positive
intercepts at all vertices basal in that tree and no zero intercepts. Suppose a larger
directed map contains the tree, possibly with additional links.
For each originally positive-growth vertex which eats in the
larger map, require a directed path to a species basal in that map,
with every vertex after that consumer outside $S$. Then the larger map admits a
strict cycle with exactly the same changes in membership, negative
intercepts for all consumers and positive ones at all basal vertices.
Every transfer efficiency may be specified in advance.
\end{theorem}
Here a link $i\to j$ contributes $e_{ij}a_{ij}x_j$ to rate $i$
and $-a_{ij}x_i$ to rate $j$, with $e_{ij},a_{ij}>0$. Opposite links
are added separately and self-links are omitted. The realization
can be taken diagonally stable, meaning the negative rate matrix
$M$ in $r=b-Mx$ admits a positive diagonal $H$ with
$HM+M^\top H$ positive definite.
\begin{proof}
Scale the tree's rows by positive factors so that its ratios are
the prescribed efficiencies. This is possible by propagation from
a root. It preserves all signs and diagonal stability. Use $b_i$
for the resulting intercepts. Each originally negative vertex
already eats within the tree and needs no change.

From each vertex needing external food choose a first exterior
prey with a route as stated. At exterior vertices choose one
prey each along decreasing exterior distance to a vertex outside
$S$ that is basal in the larger map.
The union of the exterior paths forms a forest directed towards
basal roots, even if several first prey coincide or paths merge. Make every vertex of this
forest permanently resident. In isolation it has a strictly
positive equilibrium $y$ with the required growth signs.
Indeed, take all strengths and damping one and $y_i=\theta^k$
at distance $k$ to its root. Choose intercepts to balance there.
For small positive $\theta$ the input from the parent of each
nonroot dominates damping and all losses to its children, giving
a negative intercept. Roots have positive intercepts.

Multiply these exterior intercepts by $L$ and rescale exterior
abundances as $x_j=Lz_j$. For each first link $i\to j$ change
the old intercept $b_i>0$ to $-1$ and give the link strength
\[
 a_{ij}=(b_i+1)/(L e_{ij}y_j).
\]
At $z=y$ the old input is restored exactly. In the exterior
equations divided by $L$ the new loss terms are $O(L^{-2})$
on bounded old abundances. Set remaining links temporarily to
zero. Give each unused basal species a positive isolated equilibrium
and keep it resident throughout. Leave unused consumers absent
with negative intercepts. These choices add independent scalar
balances or strict negative rates.
For every old support, at $1/L=0$ the joint balances are block
triangular with invertible diagonal blocks, and have the old
solution together with $z=y$. By continuity all desired
positivities and strict rate signs persist for large finite $L$.

In the original abundance units the new connecting strengths tend
to zero. The old tree and exterior forest each have a diagonal
stability certificate, so the direct sum certificate, extended to
the isolated species, works for sufficiently large $L$.
Fix such an $L$, then turn on every omitted link with sufficiently
small positive strength. Openness preserves the certificate and
the finitely many strict signs. In particular even the unused
consumers retain negative rates throughout. Preserving the old
inequalities under this last step is why we require strict cycles.
\end{proof}

\section{Scope}

\paragraph{Growth assumptions.}
All existence statements allow choosing the coefficients.
The order $1/n$ damping scale suffices in our uniform construction.
Its necessity is open here. We bound the complexity of sign
determination without implementing it.
\begin{center}
\small
\begin{tabular}{ll}
\hline
Result & Intrinsic growth assumptions\\
\hline
Finite lists, uniform witnesses & Unrestricted\\
Sign determination & May require $b_i\le0$ at selected consumers\\
Graph count lower bound & Consumers negative, basal vertices positive\\
Restricted tree extensions & Consumers negative, basal vertices positive\\
Ambient extension & Extra feeding paths as in Theorem~\ref{ambient}\\
\hline
\end{tabular}
\end{center}

\paragraph{Containment algorithm (sketch).}
For fixed patterns one can test containment by a bottom-up tree
calculation. Root the host once and try all rootings of each pattern.
For every pattern vertex and host vertex record whether the descendant
pattern embeds there. For a child branch, carry the possible path
parities and products to feasible images of the child. At the parent,
match different child requests to distinct host branches. Keeping the
subsets of child requests already matched takes constant space per
vertex for a fixed pattern. The highest vertex of the image may be
inside a substituted edge, so also try splitting each pattern edge
into two downward paths with all pairs of parities and signs giving
the required odd path and product when the first path is read
backwards. Reversing a path of length $l$ multiplies its sign
by $(-1)^l$.
This covers every image and takes linear time in the host size for a
fixed list.

The finite theorem therefore gives an existential linear-time result
with unspecified constants, while Theorem~\ref{decide} gives a
uniform procedure with an explicit complexity bound. An effective
bound on the order of the largest minimal pattern would connect the
two results. The lifting proof uses free intercepts. Feeding
requirements at inserted species need a separate analysis. In
particular Theorem~\ref{decide} covers prey dependence without
extending Theorem~\ref{main} to it.

\section*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the arguments and prepared the manuscript.
The two-vertex substitution grew out of earlier work on oriented
paths. Claude Opus 5.6 and Fable 5.2 reviewed an earlier draft
and suggested strengthening the graph count and examining obligate
expansions. The proofs here are analytic and the complete finite bases
have not been computed. No independent human verification is claimed.


\begin{thebibliography}{9}
\bibitem{Basu} S. Basu, Algorithms in real algebraic geometry: a survey,
\href{https://www.math.purdue.edu/~sbasu/raag_survey2011_final.pdf}{survey,
Theorem 2.15}, see also
\href{https://arxiv.org/abs/1409.1534}{arXiv:1409.1534}.
For background see S. Basu, R. Pollack and M.-F. Roy,
\href{https://doi.org/10.1007/3-540-33099-2}{\emph{Algorithms in Real Algebraic Geometry}},
2nd ed., Springer (2006).
\bibitem{B} M.~C. Bortolan, P. Kalita, J.~A. Langa and R.~O. Moura,
Preventing cycles in Lotka--Volterra systems,
\href{https://arxiv.org/abs/2611.26473v1}{arXiv:2611.26473v1} (2026).
\bibitem{HS} J. Hofbauer and S.~J. Schreiber,
Permanence via invasion graphs: incorporating community assembly into
modern coexistence theory, \emph{J. Math. Biol.} \textbf{85} (2022), 54,
\href{https://doi.org/10.1007/s00285-022-01815-2}{doi:10.1007/s00285-022-01815-2}.
\bibitem{K} J.~B. Kruskal, Well-quasi-ordering, the tree theorem, and
Vazsonyi's conjecture, \emph{Trans. Amer. Math. Soc.} \textbf{95}
(1960), \href{https://www.cs.tau.ac.il/~nachumd/term/Kruskal.pdf}{210--225}.
\bibitem{Hig} G. Higman, Ordering by divisibility in abstract algebras,
\emph{Proc. Lond. Math. Soc.} (3) \textbf{2} (1952),
\href{https://doi.org/10.1112/plms/s3-2.1.326}{326--336}.
\bibitem{NW} C.~St.~J.~A. Nash-Williams, On well-quasi-ordering finite trees,
\emph{Proc. Cambridge Philos. Soc.} \textbf{59} (1963),
\href{https://doi.org/10.1017/S0305004100003844}{833--835}.
\bibitem{P} \emph{Feeding directions and invasion cycles on paths}, deposited by J. Winters,
\href{https://hexagonmath.org/2612.11539v1}{Hexagon 2612.11539v1} (2026).
\bibitem{S} S. Senge, Food webs without loops can still have invasion cycles,
\href{https://hexagonmath.org/2612.08784v1}{Hexagon 2612.08784v1} (2026).
\bibitem{SS} J.~W. Spaak and S.~J. Schreiber,
Building modern coexistence theory from the ground up: The role of community
assembly, \emph{Ecol. Lett.} \textbf{26} (2023), 1840--1861,
\href{https://doi.org/10.1111/ele.14302}{doi:10.1111/ele.14302}.
\end{thebibliography}
\end{document}